\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\IfFileExists{microtype.sty}{\usepackage{microtype}}{}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={Optimal selection of matrix units and idempotent Schur multipliers}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Frob}{\mathrm F}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\Tr}{Tr}

\title{Optimal selection of matrix units\\and idempotent Schur multipliers}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
For every real $2<p<\infty$, an $n\times n$ matrix contains at least
$\tfrac12 n^{1+2/p}$ positions whose matrix units form an unconditional
family in the Schatten class $S_p$, with constant depending only on $p$.
This answers the question of Harcharras, Neuwirth and Oleszkiewicz
about the ordinary $\sigma(p)$ exponent for squares.
More generally, in $m\times n$ rectangles with $m\le n$ the optimal order
$n m^{2/p}$ is attainable with uniform constants precisely when the longer
side is at most polynomial in the shorter side for all sufficiently large
$m$. Every sequence of optimal square supports gives an idempotent
Schur multiplier bounded exactly for the exponents in $[p/(p-1),p]$.
The proof selects a random set of entries. A trace potential bounds
the number of inaccurate predictions needed to describe a Gram matrix
at successive resolutions. Two deviation bounds for the same descriptions
yield a strong Schatten estimate without a logarithmic loss.
These results address ordinary unconditionality. Complete
unconditionality, optimal finite operator-valued Fourier selection
and an infinite Fourier set with an exact exponent remain outside
their scope.
\end{abstract}

\section{Statements and background}

Throughout, fix a real number $2<p<\infty$. Write $[n]=\{1,\dots,n\}$.
For a complex $m\times n$ matrix $X$, let
$\|X\|_r$ be the $\ell_r$ norm of its singular values, with
$\|X\|_\infty=\|X\|_{\op}$. We use the ordinary trace. A support
$I\subset [m]\times[n]$ is a $\sigma(p)$ set with constant $D$ if
\[
 \|\eps\circ X\|_p\le D\|X\|_p
 \quad\text{for every }X\text{ supported on }I
 \text{ and every choice of signs }\eps_{ij}\in\{-1,1\}.
\]
Here $\circ$ denotes entrywise multiplication. Write $S_q^n$ for the
space of $n\times n$ matrices with norm $\|\cdot\|_q$ and $S_q$ for
the corresponding Schatten class on $\ell_2(\N)$. Thus one selects $I$
before seeing either the coefficients or the signs. Put
$P_I X=\ind_I\circ X$. With $r_i$ and $c_j$ denoting the Euclidean
lengths of the rows and columns of $X$, set
\[
 R_p(X)=\left(\sum_i r_i^p+\sum_j c_j^p\right)^{1/p}.
\]
This convention differs from taking the maximum of the two norms
by at most a factor of $2^{1/p}$.

\begin{theorem}[Selection]\label{main}
Fix $2<p<\infty$ and $\gamma\ge1$. For $1\le m\le n\le m^\gamma$
there is an $I\subset[m]\times[n]$ with
\begin{equation}\label{eq:main}
 |I|\ge\tfrac12 n m^{2/p},\qquad
 \|X\|_p\le C_{p,\gamma}R_p(X)
 \quad\text{whenever }\operatorname{supp} X\subset I .
\end{equation}
Independent selection with probability $m^{2/p-1}$ gives both conclusions
with probability tending to one as $m\to\infty$. In particular, taking
$m=n$ gives a $\sigma(p)$ set with constant depending only on $p$.
\end{theorem}

\begin{theorem}[Rectangular threshold]\label{aspect}
Every $\sigma(p)$ set with constant $D$ in an $m\times n$ rectangle,
$m\le n$, has cardinality at most $C_p D^2 n m^{2/p}$.
For a family of such dimensions the following conditions are equivalent.
\begin{enumerate}
\item There are fixed $a>0$ and $D<\infty$ such that each rectangle
admits a $\sigma(p)$ set with constant $D$ and size at least $a n m^{2/p}$.
\item There exist $m_0$ and $\gamma<\infty$ such that $n\le m^\gamma$
for all members with $m\ge m_0$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Exact exponent]\label{schur}
Suppose that $I_n\subset[n]^2$ are $\sigma(p)$ sets with the same
constant $D$ and $|I_n|\ge a n^{1+2/p}$ for some $a>0$. For $p\le q\le\infty$,
\begin{equation}\label{eq:sharp}
 c\,n^{1/p-1/q}\le
 \|P_{I_n}\colon S_q^n\longrightarrow S_q^n\|
 \le C\,n^{1/p-1/q},
\end{equation}
where $c,C$ depend only on $a,D,p$. The union of the $I_n$ on disjoint
diagonal blocks is the support of a single idempotent Schur multiplier
bounded on $S_q$ exactly when $p/(p-1)\le q\le p$, among $1\le q\le\infty$.
The same union is a $\sigma(p)$ set and fails to be a $\sigma(q)$ set
for every $q>p$.
\end{theorem}

Harcharras, Neuwirth and Oleszkiewicz proved the rectangular upper
bound and asked about its sharpness on squares at non-even exponents
\cite[Theorem~4.2 and the paragraph following it]{HNO}.
Theorem~\ref{main} answers the ordinary $\sigma(p)$ version of that question
up to a constant factor. Theorems~\ref{main} and~\ref{schur} extend both
parts of Pisier and Xu's Corollary~9.12 to all real $p>2$, as proposed
in the subsequent Remark~(ii) \cite[p.~1505]{PX}.
Harcharras obtained results for even exponents using noncommutative
Fourier sets \cite[Theorems~4.8 and~5.1]{H}.
For general Schur symbols, Caspers and Wildschut give simultaneous
separation from all larger finite exponents \cite[Remark~3.5]{CW}.
The symbol here takes only the values zero and one.
Our selection uses scalar entries. The argument leaves open whether
one can replace each entry by an arbitrary matrix block with a constant
independent of the block size.

The selection method draws on Talagrand's partition method
and his treatment of the scalar $\Lambda(p)$ problem
\cite[Sections~4.2 and~19.3]{T}. Its input here
is a deterministic bound on the cost of predicting the entries of
a positive semidefinite matrix. We first establish the bound on
a square of the larger dimension. The shorter dimension determines
the sampling density and the point where the singular value estimate
changes scale.

Throughout, constants denoted by $C$ may increase from line to line.
Subscripts indicate allowed dependencies. We write $A\lesssim_p B$
for $A\le C_p B$. All logarithms are natural unless a base is displayed.

\section{A uniform estimate for random entries of Gram matrices}

Let $\mathcal K$ consist of the $2n\times2n$ positive semidefinite
matrices with diagonal entries at most one. For $P\in\mathcal K$ set
\[
 f(x)=(1+x)\log(1+x)-x,\qquad \Phi(P)=\Tr f(P).
\]
For $I\subset[n]^2$ put
\[
 T_I(P)=\sum_{(i,k)\in I}|P_{i,n+k}|^2,\qquad T(P)=T_{[n]^2}(P).
\]

\begin{lemma}[Two estimates on one sample]\label{gram}
Let $n\ge2$, $0<\beta<1/2$, $\delta=n^{-2\beta}$. Include each
position of $[n]^2$ in $I$ independently with probability $\delta$.
Outside an event of probability at most $2(2n)^{-4}/(1-2e^{-4})$,
every $P\in\mathcal K$ satisfies
\begin{align}
 T_I(P)&\le C_\beta\big(1+\Phi(P)+n^{-\beta}T(P)\big),\label{eq:large}\\
 T_I(P)&\le C\big((1+\Phi(P))\log(2n)+\delta T(P)\big).\label{eq:small}
\end{align}
In \eqref{eq:large} the constant is uniform when $\beta$ is bounded
below by a positive number.
\end{lemma}

\begin{proof}
\emph{The cost of a constraint.}
Write $W_P=(\mathrm{Id}+P)^{1/2}-\mathrm{Id}$, where $\mathrm{Id}$
denotes the identity. Each row of $W_P$ has Euclidean length at most one
because $W_P^2\le P$. From $P=2W_P+W_P^2$ and the Cauchy--Schwarz
inequality we get
\begin{equation}\label{eq:lipschitz}
 \max_{i,k}|H_{ik}-Q_{ik}|
 \le 4\|W_H-W_Q\|_{\Frob}\qquad(H,Q\in\mathcal K).
\end{equation}
Indeed, in the difference of the squares write
$(W_H-W_Q)W_H+W_Q(W_H-W_Q)$ and use the row and column bounds.
Here $\|\cdot\|_{\Frob}=\|\cdot\|_2$ is the Frobenius norm.

For $P,M\in\mathcal K$ we have
\begin{equation}\label{eq:entropy}
 \Phi(P)-\Phi(M)-\Tr\big(\log(\mathrm{Id}+M)(P-M)\big)
 \ge \|W_P-W_M\|_{\Frob}^2 .
\end{equation}
Expand both sides in orthonormal eigenbases of $P$ and $M$. The
squared moduli of the inner products between the two bases form a
matrix with all row and column sums one. With these numbers as weights,
the required scalar inequality for the eigenvalues shifted by one is
\[
 x\log(x/y)-x+y\ge(\sqrt x-\sqrt y)^2.
\]
The difference equals $2yz(z\log z-z+1)\ge0$ for $z=\sqrt{x/y}$.
Using \eqref{eq:entropy} for $P=H,Q$ with $M=(H+Q)/2$, and adding,
we find
\begin{equation}\label{eq:midpoint}
 \Phi(H)+\Phi(Q)-2\Phi(M)\ge\tfrac12\|W_H-W_Q\|_{\Frob}^2.
\end{equation}

Consider a nonempty convex subset $\mathcal C$ of $\mathcal K$.
Write $v(\mathcal C)=\inf_{Q\in\mathcal C}\Phi(Q)$.
For each such set and each required precision $t>0$, fix in advance
a representative $H\in\mathcal C$ with
$\Phi(H)\le v(\mathcal C)+t^2/128$. The infimum is finite since
$f\ge0$ on $[0,\infty)$. Let $\ell$ be a signed real or imaginary
coordinate of the upper right $n\times n$ block. If
\[
 \mathcal C'=\{Q\in\mathcal C:\ell(Q)\ge\ell(H)+t\}
\]
is nonempty, then
\begin{equation}\label{eq:increment}
 v(\mathcal C')\ge v(\mathcal C)+t^2/64.
\end{equation}
For each $Q\in\mathcal C'$ the midpoint belongs to $\mathcal C$,
and \eqref{eq:lipschitz} and \eqref{eq:midpoint} give
$\Phi(Q)\ge2v(\mathcal C)+t^2/32-\Phi(H)$. This proves
\eqref{eq:increment}.

\emph{Encoding successive approximations.}
Fix a target $P\in\mathcal K$. Start with $\mathcal C=\mathcal K$.
At stage $j=1,\ldots,J$, where $J=\lceil3\log_2 n\rceil+2$, use
$t_j=2^{-j}$. Take the representative $H$ of the current set at
precision $t_j$. If some signed coordinate satisfies
$\ell(P)-\ell(H)>t_j$, record that coordinate, replace $\mathcal C$
by $\mathcal C'$ as above, and repeat at the same precision.
Otherwise record an end-of-stage symbol, put $Z_j=H$, and continue
to the next stage, retaining all the constraints.

The set always contains $P$. Every stage ends after finitely many
steps by \eqref{eq:increment} and the bound $v(\mathcal C)\le\Phi(P)$.
Writing $d_j$ for the number of constraints added at stage $j$, we have
\[
 \sum_{j=1}^J t_j^2 d_j\le64\Phi(P),\qquad
 \max_{i,k\le n}|P_{i,n+k}-(Z_j)_{i,n+k}|\le\sqrt2\,t_j .
\]
There are $4n^2+1$ symbols, including the end-of-stage symbol.
Use $\lceil\log_2(4n^2+1)\rceil$ bits per symbol. All representatives,
including those used to set the thresholds of the half-spaces, can
be recovered from the history alone. In particular, the decoding rule
is fixed before the random sample is drawn. If $L_j$ is the length in
bits through stage $j$, then
\begin{equation}\label{eq:cost}
 \sum_{j=1}^J t_j^2 L_j
 \le C\log(2n)\sum_{h=1}^J t_h^2(1+d_h)
 \le C\log(2n)(1+\Phi(P)).
\end{equation}
The first inequality sums the cost of stage $h$ against
$\sum_{j\ge h}t_j^2$. Retaining earlier constraints is essential
to the second inequality.

\emph{Sampling the level sets.}
Each completed stage gives a mask
\[
 M_j=\{(i,k)\in[n]^2: |(Z_j)_{i,n+k}|\ge4t_j\}.
\]
A target entry of modulus $v\ge6t_j$ belongs to $M_j$, and membership
implies $v\ge2t_j$. Consequently
\begin{equation}\label{eq:masks}
 \sum_{j=1}^J t_j^2|M_j|\le C T(P),\qquad
 T_I(P)\le C\left(1+\sum_{j=1}^J t_j^2|I\cap M_j|\right).
\end{equation}
Indeed the first estimate sums a geometric series for each entry.
In the second, take the first $j$ with $6t_j\le v$ whenever it exists.
Then $v<12t_j$. All the remaining entries together contribute at most
$36n^2 t_J^2\le36$.

Any string of $L$ bits decodes to at most one final mask $M$.
Ignore invalid strings and those ending inside a stage.
For this fixed $M$, the binomial variable $X=|I\cap M|$ satisfies
$\E e^{\lambda X}\le\exp((e^\lambda-1)\delta |M|)$. Thus
\begin{equation}\label{eq:markov}
 X\le\frac{(e^\lambda-1)\delta|M|+4(L+\log(2n))}{\lambda}
\end{equation}
except on an event of probability at most $e^{-4(L+\log(2n))}$.
Use both $\lambda=\beta\log n$ and $\lambda=1$. Taking a union
bound over at most $2^L$ strings of each length $L\ge0$ gives the
exceptional probability in the lemma. Every prefix ending a stage
is included in this count. We may therefore take $M=M_j$ and $L=L_j$
simultaneously for every target and every stage. Summing
\eqref{eq:markov} with weights $t_j^2$ and using \eqref{eq:cost}
and \eqref{eq:masks} proves \eqref{eq:large} and \eqref{eq:small},
since $\log(2n)\le2\log n$.
\end{proof}

\section{From Gram matrices to singular values}

\begin{proof}[Proof of Theorem~\ref{main}]
The case $m=n=1$ is immediate. Otherwise $2\le m\le n\le m^\gamma$.
Put
\[
 b=\tfrac12-\tfrac1p,\qquad \eta=\tfrac1p,\qquad
 \beta=b\,\frac{\log m}{\log n}\in[b/\gamma,b].
\]
Draw a sample on $[n]^2$ as in Lemma~\ref{gram}, with
$\delta=m^{-2b}$, and restrict it to the first $m$ rows. Denote the
restriction by $I$. We use both bounds of the lemma on this one sample,
padding matrices with zero rows as needed. In this section the constants
in $\lesssim$ depend only on $p,\gamma$.

The mean of $|I|$ is $\mu=nm^{2/p}$ and its variance is at most
$\mu$. Hence the size condition holds with probability tending to one.
To obtain existence at every size, Cauchy--Schwarz gives
\[
 \Prb\{|I|\ge\mu/2\}\ge\frac{\mu^2}{4\E |I|^2}
 \ge\frac{\mu}{4(1+\mu)}\ge\frac16.
\]
The first inequality follows by bounding the expectation on the
complement by $\mu/2$. The exceptional probability in Lemma~\ref{gram}
is strictly less than $1/6$ for $n\ge2$, so a sample satisfying
all the requirements exists.

\emph{Testing partial isometries.}
Let $U,V$ be matrices of sizes $m\times k,n\times k$ with orthonormal
columns, $1\le k\le m$. Put $Y=UV^*$ and denote the row lengths of
$U,V$ by $\alpha_i,\nu_j$. Each is at most one, with
$\sum_i\alpha_i^2=\sum_j\nu_j^2=k$. For $0<A\le1$ let
\[
 (Y_{\le A})_{ij}=Y_{ij}\ind_{\{\max(\alpha_i,\nu_j)\le A\}}.
\]
We claim that
\begin{equation}\label{eq:kyfan}
 \|P_I Y_{\le A}\|_{\Frob}\lesssim
 \sqrt k\,(A^{1-\eta}+m^{-b}).
\end{equation}
Replace the rows longer than $A$ in $U,V$ by zero and pad the first
matrix to $n$ rows. Stack the two resulting matrices into $W$.
Then $G=A^{-2}WW^*\in\mathcal K$ has trace at most $2k/A^2$
and operator norm at most $2/A^2$, since $W^*W\le2\mathrm{Id}$.
Using $f(x)\le x\log(1+x)$ gives
\[
 \Phi(G)\le(2k/A^2)\log(1+2/A^2),\qquad T(G)\le k/A^4 .
\]
The latter bound uses the padded upper right block $A^{-2}Y_{\le A}$
and $\|Y\|_{\Frob}^2=k$. Multiply the two bounds of Lemma~\ref{gram}
by $A^4/k$. For $Z=k^{-1}\|P_IY_{\le A}\|_{\Frob}^2$ we obtain
\[
 \begin{aligned}
 Z&\lesssim A^2\log(2/A)+m^{-b},\\
 Z&\lesssim A^2\log(2/A)\log(2n)+m^{-2b}.
 \end{aligned}
\]
If $A\ge m^{-b/2}$, use the first estimate and $m^{-b}\le A^2$.
If $A<m^{-b/2}$, use the second estimate and
$\log(2n)\lesssim\log(2/A)$. In both cases
$Z\lesssim A^{2-2\eta}+m^{-2b}$, since $A^{2\eta}\log^2(2/A)$
is bounded. This proves \eqref{eq:kyfan}.

\emph{Summing the singular values.}
For $X$ supported on $I$ let $z_1\ge z_2\ge\cdots$ be its row
and column lengths rearranged together and extended by zeros. Write
\[
 S_t=\sum_{i\le t}z_i^2,\qquad h(t)=t^{-b}\sqrt{S_t}\quad(t\in\N).
\]
We will use
\begin{equation}\label{eq:hardy}
 \left(\sum_{u\ge0}h(2^u)^p\right)^{1/p}
 \lesssim R_p(X).
\end{equation}
Indeed, put $B_0=\{1\}$ and $B_j=(2^{j-1},2^j]\cap\N$ for
$j\ge1$, and $w_j=(\sum_{i\in B_j} z_i^p)^{1/p}$. The Euclidean
norm on $B_j$ is at most $2^{jb} w_j$ by H\"older's inequality.
Hence $h(2^u)\le\sum_{j=0}^u 2^{-b(u-j)}w_j$.
The triangle inequality in $\ell_p$ and the convergence of
$\sum_{j\ge0}2^{-bj}$ give \eqref{eq:hardy}.

Let $s_1\ge\cdots\ge s_m$ be the singular values of $X$.
For each $k$ take as $U,V$ the first $k$ left and right singular
vectors, so that $k s_k\le\Tr(Y^*X)=\sum_{i=1}^k s_i$.
Let $A_l=2^{-l}$ and $l_0=\lceil b\log_2 m/(1-\eta)\rceil$.
Split
\[
 Y=\sum_{0\le l<l_0}(Y_{\le A_l}-Y_{\le A_l/2})+Y_{\le A_{l_0}}.
\]
By \eqref{eq:kyfan}, the final term contributes at most
$C\sqrt k\,m^{-b}\|X\|_{\Frob}$ to the pairing.
In a term with $l<l_0$ put $A=A_l$, so $A^{1-\eta}>m^{-b}$.
This term keeps a subset of the entries of $Y_{\le A}$, and its
restriction to $I$ has Frobenius norm at most $C\sqrt k\,A^{1-\eta}$.
Each entry it keeps lies in a row with $\alpha_i>A/2$ or a column
with $\nu_j>A/2$. There are at most $8k/A^2$ such rows and columns
altogether. Thus the sum of squared moduli of $X$ over these entries
is at most $S_{8k/A^2}$. By Cauchy--Schwarz, multiplying the pairing
by $k^{1/p-1}$ gives
\begin{equation}\label{eq:sum}
 k^{1/p}s_k\lesssim
 \sum_{0\le l<l_0}A_l^{1-\eta-2b} h(2^{3+2l}k)
 + k^{-b}m^{-b}\|X\|_{\Frob}.
\end{equation}
Here $1-\eta-2b=1/p>0$.

Take the $\ell_p$ norm over $k=2^u\le m$. In \eqref{eq:sum} each
shifted sequence of values of $h$ is controlled by \eqref{eq:hardy},
and the weights $2^{-l/p}$ are summable. The last term is controlled by
$\sum_{u\ge0}2^{-bpu}<\infty$ and
$m^{-b}\|X\|_{\Frob}\le(\sum_i r_i^p)^{1/p}$. Since
\[
 \sum_{k=1}^m s_k^p\le\sum_{2^u\le m}2^u s_{2^u}^p,
\]
this proves \eqref{eq:main}. For arbitrary $X$, applying scalar
Jensen to the spectral decompositions of $XX^*$ and $X^*X$ on
each coordinate gives
\begin{equation}\label{eq:jensen}
 \sum_i r_i^p\le\|X\|_p^p,\qquad \sum_j c_j^p\le\|X\|_p^p.
\end{equation}
Changing signs preserves $R_p$. This proves the unconditionality
claim as well.
\end{proof}

\section{Upper bounds and the rectangular threshold}

We record an elementary moment argument so that the converse estimates
below can be applied to any family satisfying the sign definition.

\begin{lemma}\label{signs}
For independent uniform signs and $2<p<\infty$ one has
\[
 \big(\E\|\eps\circ X\|_p^p\big)^{1/p}
 \le \sqrt{2(p-1)}\,R_p(X).
\]
Consequently, on any $\sigma(p)$ support with constant $D$ one has
$\|X\|_p\le D\sqrt{2(p-1)}\,R_p(X)$.
\end{lemma}

\begin{proof}
For self-adjoint matrices $A_i$ of the same size put
$S=\sum_i\eps_i A_i$, $V=\sum_i A_i^2$ and $g(t)=t|t|^{p-2}$.
We show that
\begin{equation}\label{eq:rad}
 \E\Tr|S|^p\le2(p-1)\E\Tr(V|S|^{p-2}).
\end{equation}
Expand $\Tr|S|^p=\sum_i\eps_i\Tr(A_i g(S))$. For one summand
fix the other signs and denote the two possible values of $S$ by
$B$ and $C$, with $B-C=2A_i$. Its conditional expectation is
$\tfrac14\Tr((B-C)(g(B)-g(C)))$. Let $x_u,y_v$ denote the eigenvalues
in orthonormal eigenbases $e_u,f_v$ of $B,C$. Then the expectation equals
\[
 \tfrac14\sum_{u,v}(x_u-y_v)(g(x_u)-g(y_v))
                    |\langle e_u,f_v\rangle|^2.
\]
The scalar mean value theorem gives
$|g(x)-g(y)|\le(p-1)|x-y|(|x|^{p-2}+|y|^{p-2})$.
Since $(x_u-y_v)\langle e_u,f_v\rangle=2\langle e_u,A_i f_v\rangle$,
the last display is at most
\[
 (p-1)\Tr\big(A_i^2(|B|^{p-2}+|C|^{p-2})\big).
\]
Averaging and summing proves \eqref{eq:rad}.
Apply scalar H\"older to the eigenvalue pairs of $V,|S|$, weighted
by the squared overlaps of their eigenbases, and to the probability
space. This bounds the expectation on the right of \eqref{eq:rad} by
$(\Tr V^{p/2})^{2/p}(\E\Tr |S|^p)^{1-2/p}$ before the factor $2(p-1)$.
Cancel the common power when the moment is positive. A zero moment already gives the desired upper bound.

Apply this estimate to the self-adjoint dilation with off-diagonal
blocks $\eps\circ X$ and $(\eps\circ X)^*$ and diagonal blocks zero.
Each sign labels a single entry and its adjoint. Then $V$ is diagonal
with entries $r_i^2,c_j^2$, and $\Tr|S|^p=2\|\eps\circ X\|_p^p$.
This proves the stated bound. On a $\sigma(p)$ support the same
signs restore $X$ from $\eps\circ X$, which proves the consequence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{aspect}]
Write $e=|I|>0$, with row and column degrees $d_i$ and $h_j$.
Set $X_{ij}=(d_i+h_j)^{-1/2}$ on $I$ and zero elsewhere. The row
and column lengths are at most one. Testing with the unit vectors
$(\sqrt{d_i/e})_i$ and $(\sqrt{h_j/e})_j$ gives
\begin{equation}\label{eq:density}
 \|X\|_\infty\ge \frac1e\sum_{(i,j)\in I}
 (d_i^{-1}+h_j^{-1})^{-1/2}\ge\sqrt{\frac{e}{m+n}}.
\end{equation}
Indeed, $x\mapsto x^{-1/2}$ is convex and
$\sum_{(i,j)\in I}(d_i^{-1}+h_j^{-1})$ counts the nonisolated vertices. From \eqref{eq:density} alone and
$R_p(X)^p\le m+n$ one would lose a factor in long rectangles.
Instead note that the row lengths are at most one, so
$\sum_j c_j^2=\sum_i r_i^2\le m$ and $R_p(X)^p\le2m$.
Lemma~\ref{signs} now gives $e\le C_p D^2 n m^{2/p}$.
The case $e=0$ is trivial.

Suppose condition~(1) of the theorem holds. A subrectangle inherits
the sign bound by zero extension. Choose an integer $t\ge2$ with
$t^{1-2/p}>C_pD^2$ for the constant just obtained. No support in
the family can contain a complete $t\times t$ rectangle. Counting sets
of $t$ rows in a column gives, with $\bar h=e/n\ge a m^{2/p}$,
\[
 n\binom{\lfloor\bar h\rfloor}{t}
 \le\sum_{j=1}^n\binom{h_j}{t}
 \le(t-1)\binom mt .
\]
For the first inequality use the increasing first differences of
$u\mapsto\binom ut$ on the nonnegative integers, with zero values
for $u<t$. Equivalently, balance the column degrees by transfers of
one unit. When $\bar h\ge2t$, the display gives
$n\le(t-1)(2/a)^t m^{(1-2/p)t}$. For all sufficiently large $m$,
the fixed prefactor is at most $m$, as required.

Conversely, for $m\ge m_0$ apply Theorem~\ref{main}, increasing
$\gamma$ to at least one if necessary. For $m<m_0$ the full rectangle
works, since signs preserve the Frobenius norm and
$\|X\|_{\Frob}\le m^{1/2-1/p}\|X\|_p$.
\end{proof}

\section{One projection for all larger exponents}

\begin{proof}[Proof of Theorem~\ref{schur}]
All implicit constants in this proof may depend on $p,a,D$.
Fix $I=I_n$. For every complex symbol $w$ with $|w|\le\ind_I$
entrywise, Lemma~\ref{signs} and \eqref{eq:jensen} yield
\begin{equation}\label{eq:allweights}
 \|w\circ X\|_p\lesssim R_p(w\circ X)\le R_p(X)\lesssim\|X\|_p
\end{equation}
on the whole matrix space. Since $\|X\|_q\le\|X\|_p\le
n^{1/p-1/q}\|X\|_q$ for $p\le q\le\infty$, this proves the upper
estimate in \eqref{eq:sharp}.

\emph{A large rectangle with bounded degrees.}
Let $K\ge a$ be the upper bound constant in Theorem~\ref{aspect}
including the factor $D^2$. Put $\rho=(a/(4K))^{p/2}$.
Discard the $\lfloor\rho n\rfloor$ rows of largest degree and the
same number of columns of largest degree, both measured in $I$.
By the rectangular bound, each deletion removes at most
$Kn(\rho n)^{2/p}=a n^{1+2/p}/4$ entries. Let $R,S$ be the retained
rows and columns and $H=\ind_{I\cap(R\times S)}$, padded with zeros to
order $n$. Then
\begin{equation}\label{eq:trim}
 \|H\|_2^2\ge(a/2)n^{1+2/p},\qquad
 \Delta(H)\le\frac{|I|}{\lfloor\rho n\rfloor+1}
 \le (K/\rho)n^{2/p},
\end{equation}
where $\Delta$ is the maximum row or column degree. The degree bound
uses the ordering before deletion. Thus
$\|H\|_p\lesssim R_p(H)\le(2n)^{1/p}\sqrt{\Delta(H)}\lesssim n^{2/p}$.
For $\theta=(p-2)/(2(p-1))$ one has
$1/2=\theta+(1-\theta)/p$. H\"older gives
\[
 n^{1/2+1/p}\lesssim\|H\|_2
 \le\|H\|_1^\theta\|H\|_p^{1-\theta}.
\]
It follows that $\|H\|_1\gtrsim n^{1+1/p}$.

\emph{One unitary test.}
Write a full singular value decomposition $H=V\Sigma W^*$
and take $U=VW^*$. Then $U$ is unitary and
$\Tr(H^*U)=\|H\|_1$. With $\xi=n^{-1/2}\ind_R$ and
$\zeta=n^{-1/2}\ind_S$, both of length at most one, we have
\[
 \|P_I U\|_q\ge|\xi^*P_I(U)\zeta|
 =n^{-1}|\Tr(H^*U)|\gtrsim n^{1/p}.
\]
Dividing by $\|U\|_q=n^{1/q}$ proves \eqref{eq:sharp}. The vectors
implement the deletion in the test, so the projection still acts
on the original support $I$. The test is independent of $q$.

\emph{The infinite multiplier.}
Partition $\N$ into consecutive blocks of lengths $1,2,\ldots$.
Translate $I_n$ to the $n$th diagonal block and let $A$ be their
union. Set $T X=\ind_A\circ X$ on finitely supported matrices.
Deleting off-diagonal blocks is contractive in each Schatten norm.
Indeed, average conjugations by diagonal unitaries that carry one
independent random sign on each of the finitely many relevant blocks.
The remaining block norms add in $\ell_p$, so \eqref{eq:allweights}
gives a uniform bound on $T$ in $S_p$. The identity $T^2=T$ follows
entrywise. For any $q>p$ the single-block unitary tests in
\eqref{eq:sharp} make the norm ratio unbounded along the same
sequence of blocks. This includes the operator norm, whether tested
on compact operators or on all bounded operators.

For completeness we verify the exact interval. On any finite section
the real symbol makes $T$ self-adjoint for the trace pairing. Duality
gives equal operator norms at conjugate exponents, including $1$ and
$\infty$. In finite dimensions this duality follows by expanding the
pairing in two singular value decompositions. The absolute products
of the left and right basis overlaps form a matrix with row and
column sums at most one by Cauchy--Schwarz. Scalar H\"older gives
the upper bound, and aligned singular vectors give equality by
scalar duality. Thus the norms are uniformly bounded at $p'=p/(p-1)$
and unbounded along the sections at every $q<p'$.

For $1/q=(1-t)/p'+t/p$ with $0<t<1$, let $q'=q/(q-1)$ and take
$X=V\Sigma W^*$, $Y=L\Gamma M^*$ of respective norms one in
$S_q,S_{q'}$. On $0\le\Re z\le1$ set
\[
 X_z=V\Sigma^{q((1-z)/p'+z/p)}W^*,\qquad
 Z_z=M\Gamma^{q'((1-z)/p+z/p')}L^*.
\]
Zero singular values stay zero. The bounded analytic function
$\Tr(Z_z T(X_z))$ is bounded on both boundary lines by the common
endpoint bound, since the corresponding dual norms are one.
Apply the maximum principle after multiplying by $e^{\eps z^2}$
on rectangles of increasing height, then let $\eps\downarrow0$.
At $z=t$ this gives the same bound for $\Tr(Y^*T(X))$.
For every finite exponent, finitely supported matrices are dense
in the Schatten class. One first truncates a singular value expansion,
then truncates each of the finitely many vectors in coordinates.
The norm of a rank-one matrix is the product of the vector lengths.
Since matrix entries are continuous in Schatten norm, each bounded
extension retains the prescribed symbol and idempotence.

Finally \eqref{eq:allweights} on each block gives unconditionality
of the matrix units on $A$ in $S_p$. It also gives uniform bounds
for finite coordinate projections, hence an unconditional basis
in the closed span. For any finite $q>p$, \eqref{eq:trim} yields
$\|H\|_\infty\ge\|H\|_2^2/n\gtrsim n^{2/p}$ by testing on constant
unit vectors, while Lemma~\ref{signs} at $q$ gives signs with
$\|\eps\circ H\|_q\lesssim_q n^{1/q+1/p}$. Restoring $H$ by the
same signs shows failure of $\sigma(q)$. Fixing any such finite
$q$ and using $\|\eps\circ H\|_\infty\le\|\eps\circ H\|_q$ also
proves failure at infinity.
\end{proof}

\paragraph{AI disclosure and formal verification.}
Siyuan Li set the research goals and acceptance criteria and made
the submission decision. OpenAI's Codex, using GPT models, developed
the arguments, drafted the manuscript, implemented the Lean proofs
and carried out internal checks. The ordinary square existence
statement has been checked in Lean~4 with Mathlib, including the
factor $1/2$ in the cardinality bound, for every real $p>2$ and
every positive dimension. The formal statement uses the ordinary
trace power and quantifies over all supported complex matrices and
all choices of signs. This verification claim does not extend to the
asymptotic probability, the full rectangular criterion or the exact
interval for Schur multipliers. All arguments are given in the text.

\end{document}